\documentclass[11pt,a4paper]{article}
\usepackage[top=26mm,bottom=26mm,left=26mm,right=26mm,headheight=15pt,headsep=14pt,footskip=27pt]{geometry}

\usepackage{amsmath,amsthm,amssymb,xcolor,fancyhdr}
\definecolor{ink}{HTML}{142F4C}
\definecolor{teal}{HTML}{006D68}
\definecolor{grey}{HTML}{536774}
\usepackage[colorlinks=true,linkcolor=teal,citecolor=teal,urlcolor=teal,pdfauthor={requirebuzz},pdftitle={Oscillating mod-p Betti numbers in standard congruence towers}]{hyperref}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}

\newcommand{\F}{\mathbb F}
\newcommand{\SL}{\mathrm{SL}}
\newcommand{\cok}{\operatorname{coker}}
\newcommand{\rk}{\operatorname{rank}}
\newcommand{\ord}{\operatorname{ord}}

\newcommand{\dd}{\mathcal D}
\newcommand{\eps}{\varepsilon}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\sect}[1]{\section[#1]{\color{ink}#1}}
\newcommand{\lead}[1]{\par\smallskip\noindent{\rmfamily\bfseries\color{teal}#1}\enspace}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\begin{document}
\noindent{\small\rmfamily\bfseries\color{teal} THREE-MANIFOLDS \quad / \quad NONCOMMUTATIVE IWASAWA THEORY}\par
\vspace{6pt}
\noindent{\LARGE\bfseries\color{ink}Oscillating mod-p Betti numbers in standard\\[3pt]congruence towers of a closed hyperbolic\\[3pt]three-manifold\par}
\vspace{5pt}
\noindent\textbf{requirebuzz}\par\medskip
\noindent
One closed hyperbolic three-manifold admits, at every prime, a dense representation
in \(\SL_5(\Z_p)\) for which the first mod-\(p\) Betti number has order \(p^{23n}\)
but no leading constant. Even its normalized Ces\`aro means diverge.
The representation is obtained by evaluating a fixed polynomial matrix representation
at a single \(p\)-adic integer. The mechanism is a two-sided rank estimate at the
square-root scale for a matrix of finite group-ring words. We also give an explicit
discrete presentation with a six-dimensional nilpotent tower. These are counterexamples to the leading-term assertion of Calegari--Emerton Theorem 1.1 for dense representations; their Conjecture 1.2 for faithful representations is not addressed.
\sect{Main results}
Put \(q=p^n\), \(D_n=\SL_5(\Z/q)\), and
\[
 N_n=|D_n|=\kappa_p q^{24},\qquad
 \kappa_p=\prod_{i=2}^{5}(1-p^{-i}),\qquad c_p=\frac1{128p^2}.
\]
Here and below \(n\ge1\). For a polynomial representation \(\Phi\) and
\(\alpha\in\Z_p\), let \(M_n(\alpha)\) be the cover cut out by evaluation
at \(T=\alpha\) followed by reduction modulo \(q\). Write
\[
 L_n(\alpha)=\frac{q}{N_n}b_1(M_n(\alpha);\F_p),\qquad
 m_n(\alpha)=\min\{|a|:a\in\Z,\ a\equiv\alpha\bmod q\}.
\]

\begin{theorem}\label{main}
There are a closed connected oriented hyperbolic three-manifold \(M\) and a
homomorphism \(\Phi:\pi_1M\to\SL_5(\Z[T])\) with the following properties.
\begin{enumerate}\renewcommand{\labelenumi}{\textup{(\roman{enumi})}}
\item Every evaluation in every \(\Z_p\) has dense image. For all \(\alpha\)
one has, uniformly in that parameter,
\[
 L_n(\alpha)=70-2\dd_q(m_n(\alpha))+O_p(1/n),
 \quad
 c_p\min\{1,m^2/q\}\le\dd_q(m)\le\min\{1,m^2/q\}.
\]
The function \(\dd_q\) is a normalized finite matrix rank defined in
\eqref{trace}. The bounds hold for \(q\ge8\) and \(0\le m\le q/2\).
\item For the explicit choice \(\alpha=\sum_{j\ge3}p^{j!}\),
the sequence \(L_n\) and its Ces\`aro means both fail to converge on
every infinite arithmetic progression. The series
\(\sum_{n\ge1}b_1(M_n(\alpha);\F_p)z^n\) has natural boundary
\(|z|=p^{-23}\).
\item A dense \(G_\delta\) set of parameters has all the conclusions of
\textup{(ii)} and, on each such progression, a cluster set containing
\([70-c_p,70]\). All transcendental parameters, even at different
primes, give the same kernel before finite reduction. This kernel is nontrivial.
\end{enumerate}
\end{theorem}

\noindent In particular the normalization by \(p^{23n}\) multiplies the stated
values by \(\kappa_p\). All the filtrations here are ordinary matrix congruence
filtrations.

\clearpage
\begin{theorem}\label{tors}
For any finite nonempty set of primes one can choose a single \(M,\Phi\)
as in Theorem~\ref{main} for all primes of the set with this additional property.
For each fixed \(p,n\), the rational Betti number and the order of the entire
torsion subgroup of \(H_1(M_n(\alpha);\Z)\) are independent of \(\alpha\).
The normalized rational Betti numbers tend to \(62\), with normalization \(q/N_n\).
\end{theorem}

\begin{theorem}\label{params}
For each prime consider the family of Theorem~\ref{main} or \ref{tors}.
The set of \(\alpha\) with \(70\) as a cluster value has Hausdorff dimension
\(1/2\) for the usual \(p\)-adic metric. Even requiring the whole interval
\([70-c_p,70]\) in the cluster set on every arithmetic progression gives
dimension \(1/2\). For every nonintegral parameter with \(70\) as a cluster
value the series in Theorem~\ref{main} has the indicated natural boundary.
The set where the Ces\`aro averages approach \(70\) along a subsequence
has Hausdorff dimension zero.
\end{theorem}

\begin{theorem}[Sharp spacing for prescribed values]\label{spacing}
Let \(n_1<n_2<\cdots\) be any fixed sequence of levels. Then the following
conditions are equivalent for the family in Theorem~\ref{main}.
\begin{enumerate}\renewcommand{\labelenumi}{\textup{(\roman{enumi})}}
\item For every sequence \(y_j\in[70-c_p,70]\) there is a single
\(\alpha\in\Z_p\) with \(L_{n_j}(\alpha)-y_j\to0\).
\item \(n_{j+1}-2n_j\to+\infty\).
\end{enumerate}
The same equivalence holds in Theorem~\ref{tors} for the selected primes,
and for the explicit discrete group in Corollary~\ref{explicit} with
normalization \(q^{-5}\) and interval \([4-c_p/2,4]\).
\end{theorem}

\begin{theorem}[Rates of return to the reference tower]\label{rates}
In either manifold family let \(E_n(\alpha)=L_n(0)-L_n(\alpha)\).
For all sufficiently large \(n\),
\[
 2c_p\min(1,m_n^2/q)\le E_n(\alpha)\le 2\min(1,m_n^2/q).
\]
For \(\alpha\ne0\) define
\(\rho(\alpha)=\limsup_{n\to\infty}(-\log_p E_n(\alpha))/n\),
ignoring any initial zero terms. Then
\[
 \dim_{\rm H}\{\alpha\ne0:\rho(\alpha)=r\}=
 \begin{cases}
 1 & r=0,\\[2pt]
 (1-r)/2 & 0<r\le1 .
 \end{cases}
\]
No other rates occur. The difference \(E_n\) uses the reference value at each individual level.
\end{theorem}

Here nonintegral means outside the ordinary integers \(\Z\), including negative
integers in the excluded set. Section~\ref{digits} gives precise tests for the
two endpoint phenomena. The zero-dimensional condition and the half-dimensional
condition are different. A dense \(G_\delta\) may have dimension zero.

\lead{Comparison.}
The printed Theorem 1.1 of Calegari--Emerton \cite[p.~356]{CE} concerns compact
orientable connected three-manifolds and allows a kernel in the representation.
In dimension \(24\), the upper and lower bounds in Theorem~\ref{main} exclude
the positive index term in its alternative (1) and the dimension-specific
alternatives (3) and (4). Alternative (2) would give a limit, even if one
allowed a real coefficient and an \(o(q^{23})\) remainder. Thus the examples
contradict that published assertion. The order of growth itself is preserved.
The injectivity hypothesis of their Conjecture 1.2 fails. Theorem 1.4 of
Bergeron--Linnell--L\"uck--Sauer \cite[p.~313]{BLLS} concerns the index term
with an \(O(N_n^{1-1/24})\) error in this setting. Our index-normalized limit
is zero, in agreement with that result.

The Heisenberg examples of \cite[Theorem 1.1]{H} have a leading constant.
The interpolation of \cite[Theorems 1.1 and 5.1]{F} allows completed
coefficients and pro-\(p\) relators. Here the two relations are finite words
and the parameter occurs in the representation. Although inspired by those
examples, the growth estimates below use neither of their asymptotic theorems.
The four-component surgery in Section~\ref{surgery} extends the labelled
link construction in \cite[Lemma 4.1]{H}. The sole specialized external
existence input for hyperbolicity is \cite[Theorem A]{AKMR}. It is unnecessary
for the finitely presented example and for the closed manifold before
hyperbolization.

\lead{Idea of the proof.}
A singular diagonal entry lets us divide the evaluations of the two short words
\(U-1,V-1\) by \(u-1,v-1\) on a subspace of asymptotically
full relative dimension. The resulting rectangle of characters has side
\(m_n\). A minimum-order minor survives even when the rectangle is much
larger than the size of the minor. This last point gives control throughout
long runs of levels, including those needed for Ces\`aro divergence.

\sect{Two finite relations and an exact formula}\label{finite}
Use the class-two group
\[
 Q_q=\langle u,v,h,k,z\rangle\rtimes\langle\gamma\rangle,\qquad
 \sigma(u)=uh,\quad \sigma(v)=vk,
\]
where the first factor is \((\Z/q)^5\), the second is cyclic of order \(q\),
and \(\sigma\) denotes conjugation by \(\gamma\), fixing \(h,k,z\).
For \(a\equiv\alpha\bmod q\) of least absolute value put \(m=|a|\), and set
\[
 S=\F_p[u,v,h,k,z]/(u^q-1,v^q-1,h^q-1,k^q-1,z^q-1),\qquad
 A=\F_p[Q_q]=\bigoplus_{i=0}^{q-1} S\gamma^i.
\]
All right multiplications below act on row vectors. With \(U=u^a,V=v^a\)
in \(Q_q\), consider
\begin{equation}\label{matrix}
 R=(u-1)(v-1),\quad P=(U-1)(V-1),\qquad
 B=\begin{pmatrix}\gamma-1&0\\-P&R(\gamma-z)\end{pmatrix}.
\end{equation}
For \(t\) invertible let \(g_a(t)=(t^a-1)/(t-1)\) in the Laurent polynomial
ring, with \(g_0=0\). In \(S\) we have \(P=R d_a\), where
\(d_a=g_a(u)g_a(v)\). For \(a>0\) define
\begin{equation}\label{trace}
 T_a=\sum_{i=0}^{q-1}z^{-i}\sigma^i(d_a),\qquad
 \dd_q(a)=q^{-5}\rk_{\F_p}(S\xrightarrow{\ \cdot T_a\ }S).
\end{equation}
Use the same formula for \(T_a\) at \(a\le0\) and put \(\dd_q(0)=0\).
The substitution inverting \(u,v,h,k\) and sending \(z\) to \(zhk\) takes \(T_m\)
to \(uvT_{-m}\), since each \(\sigma^i(d_m)\) acquires the factor
\(uv(hk)^i\) relative to \(\sigma^i(d_{-m})\). Thus both signs give the same rank.

\begin{proposition}\label{red}
Write \(I=\bigcap_{i=0}^{q-1}\sigma^i(R)S\). Then
\[
 \dim_{\F_p}\cok B=3q^5-q^4+\dim I-\dim(T_a I)
                =(4-\dd_q(m))q^5+O_p(q^5/n).
\]
The estimate is uniform in the parameter, including either choice of
least representative in a tie.
\end{proposition}
\begin{proof}
The cokernel of right multiplication by \(\gamma-1\) identifies with \(S\)
under \(\pi(\sum x_i\gamma^i)=\sum x_i\). The kernel of right multiplication
by \(\gamma-z\) consists of the elements
\(w(s)=\sum_{i=0}^{q-1}s z^{-i}\gamma^i\), \(s\in S\). Such an element
belongs to \(AR\) precisely for \(s\in I\). Right multiplication by \(R\)
has kernel dimension \(q^6-q^4(q-1)^2=2q^5-q^4\), since in each summand
the rank is that of \(R\) on \(S\).
Thus right multiplication by \(R(\gamma-z)\) has nullity
\(2q^5-q^4+\dim I\). For \(yR=w(s)\),
\[
 \pi(yP)=\pi(w(s)d_a)=sT_a.
\]
Project the cokernel of \(B\) onto its second coordinate modulo
\(AR(\gamma-z)\). Its kernel is \(S/T_a I\). This proves the equality.

Here is a direct colength bound. In
\(S_1=\F_p[u,h]/(u^q-1,h^q-1)\) take
\(F(X)=\prod_{j=0}^{J-1}(X-h^j)\).
Choose \(J=O_p(q/n)\), \(J\le q\), with
\[
 J+\sum_{\ell\ge1}(p^\ell-p^{\ell-1})
                         \lfloor J/p^\ell\rfloor\ge q.
\]
Indeed for \(J=\lceil 8q/n\rceil\) and \(n\) sufficiently large, the first
\(\lfloor n/2\rfloor\) terms each contribute at least
\((1-1/p)J/2\). Use \(J=q\) for the other levels.
For every integer \(i\), \(F(h^{-i})=0\), by counting multiples of
\(p^\ell\) in the \(J\) consecutive differences and using
\(\ord_{h-1}(h^d-1)=p^{v_p(d)}\) for \(d\ne0\) before truncation.
An exact zero factor suffices as well.
Consequently \(F(u)\in(uh^i-1)S_1\) for all \(i\), and the ideal it
generates has codimension at most \(Jq\) by monicity. The independent pair
\(v,k\) gives an ideal of the same size. Their tensor product with the
\(z\)-algebra is contained in \(I\), so \(\dim S/I\le 2Jq^4\).
Restricting the domain of multiplication by \(T_a\) from \(S\) to \(I\)
costs at most this many dimensions. This proves the estimate.
\end{proof}

\sect{The square-root threshold}\label{rank}
\begin{theorem}\label{square}
For \(q\ge8\) and \(0\le m\le q/2\),
\[
 c_p\min(1,m^2/q)\le \dd_q(m)\le\min(1,m^2/q).
\]
For \(0\le m\le m'\le q/2\),
\(\left|\dd_q(m')-\dd_q(m)\right|\le ((m')^2-m^2)/q\).
\end{theorem}
\begin{proof}
In the \(z\)-basis, using \(z^j\) for inputs and \(z^{-i}\) for outputs,
multiplication by \(T_m\) has matrix
\begin{equation}\label{hankel}
 H_{ij}=\sum_{0\le a,b<m} u^a v^b\lambda_{ab}^{i+j},\qquad
 \lambda_{ab}=h^a k^b,\qquad 0\le i,j<q.
\end{equation}
Indeed the coefficient at \(z^{-i}\) uses the summand indexed by \(i+j\)
modulo \(q\). Each point contributes a rank-one outer product over the
four-variable coefficient ring, of \(\F_p\)-rank at most \(q^4\).
This proves the upper and difference bounds. Suppose \(m>0\).

\lead{A minor before truncation.}
Work first over \(K=\F_p(u,v)\) and lift \(h,k\) to \(1+X,1+Y\)
in \(K[[X,Y]]\). Let \(L=p^s\) be the largest power of \(p\) with
\(L\le m\) and \(M=L^2\le q/8\). Take the first \(M\) rows and columns
of \eqref{hankel}, denoting the minor matrix by \(H_0\). We claim that
\begin{equation}\label{detbound}
  \ord_{(X,Y)}\det H_0\le (1+1/p)M^2.
\end{equation}
The determinant expansion for the product of a Vandermonde matrix, the
diagonal weights, and the transposed matrix is
\[
 \sum_{\substack{E\subset[0,m)^2\cap\Z^2\\ |E|=M}}
  \left(\prod_{(a,b)\in E}u^a v^b\right)
  \prod_{\{x,y\}\subset E}(\lambda_x-\lambda_y)^2.
\]
For distinct points the order of the difference is
\(p^{\nu(x,y)}\), where \(\nu(x,y)\) is the largest integer \(\ell\)
for which \(x\equiv y\bmod p^\ell\) in both coordinates.
This follows by taking the first nonzero homogeneous part of
\((1+X)^{a-a'}(1+Y)^{b-b'}-1\).
The order of each squared product is
\[
 M(M-1)+2\sum_{\ell\ge1}(p^\ell-p^{\ell-1})
               \sum_{C\bmod p^\ell}\binom{|E\cap C|}{2}.
\]
At each depth the inner sum is minimized by counts differing by at most one,
as is seen by transferring one point between counts. Every transversal
of the \(M\) classes modulo \(L\) achieves all these minima simultaneously,
and only transversals do, by the term at depth \(s\) when \(s>0\).
For \(s=0\) this also holds with a single class. Their common order is at most
\[
 M^2\left(1+\sum_{\ell\ge1}(p^\ell-p^{\ell-1})p^{-2\ell}\right)
    =(1+1/p)M^2.
\]
For different classes modulo \(L\), the initial form of a difference is
independent of the chosen lifts, up to sign if the ordering changes.
The square removes the sign. The initial part at minimum order is therefore
a common nonzero homogeneous polynomial times
\[
 \prod_{C\bmod L}\;\sum_{(a,b)\in C\cap[0,m)^2}u^a v^b.
\]
Every inner sum is nonempty with distinct monomials. This proves
\eqref{detbound}, in all characteristics and even for \(m^2\gg q\).

\lead{Recovering rank in four truncated variables.}
Over \(K(t)\) with \(t\) indeterminate put \(Y=tX+W\).
Since \(q\) is a power of \(p\), the truncating ideal becomes
\((X^q,W^q)\). On setting \(W=0\) before truncation the determinant has
the exact order \(d\) in \eqref{detbound}, since a nonzero homogeneous
form does not vanish at \((1,t)\). Diagonalize the matrix over the
one-variable power series ring by moving an entry of least order to the
corner and clearing its row and column, then iterating. The pivot orders
sum to \(d\), so modulo \(X^q\) the rank is at least \(Mq-d\).
In the filtration by powers of \(W\) there are \(q\) copies of that
diagonal block. The rank is at least the sum of their ranks by block
triangularity. Field extension does not change rank. We obtain
\[
 R_0:=\rk_K(H_0\text{ on }(K[X,Y]/(X^q,Y^q))^M)
 \ \ge q(Mq-d)\ge Mq^2/2.
\]

Now select \(R_0\) independent columns of the expanded matrix over \(K\).
They have polynomial entries of degree at most \(m-1\) separately in
\(u,v\). All their multiples by \(u^i v^j\), \(0\le i,j<q-m+1\), remain
linearly independent over \(\F_p\) after imposing \(u^q=v^q=1\).
Indeed an alleged dependence has degrees below \(q\) in both variables
before reduction, so it is a polynomial identity, contrary to independence
over \(K\). They all belong to the image of the minor over the truncated
ring. Projecting to a minor cannot increase rank. It follows that
\[
 \dd_q(m)\ \ge\ \frac{R_0(q-m+1)^2}{q^5}
       \ \ge\ \frac{M}{8q},\qquad
 M>p^{-2}\min(m^2,q/8).
\]
This implies the stated bound with room to spare.
\end{proof}

\begin{corollary}[Restricted rank]\label{resrk}
Define \(\dd_q^I(m)=q^{-5}\dim_{\F_p}(T_m I)\). For all sufficiently
large \(n\), uniformly for \(0\le m\le q/2\),
\[
 c_p\min(1,m^2/q)\le \dd_q^I(m)\le\min(1,m^2/q).
\]
The difference estimate of Theorem~\ref{square} holds as well.
\end{corollary}
\begin{proof}
Suppose \(m>0\). In the independent-column argument first multiply the inputs by
\(F(u)F_v(v)\), where \(F_v\) is the polynomial for \(v,k\) analogous to
\(F\) in Proposition~\ref{red}. This places the inputs in \(I\).
The multiplier commutes with the minor and is invertible over
\(K[X,Y]/(X^q,Y^q)\), since its constant term in \(X,Y\) is
\((u-1)^J(v-1)^J\). The \(R_0\) columns therefore remain independent
over \(K\), now with separate degrees at most \(m-1+J\). Keeping
\(0\le i,j<q-m+1-J\) gives at least \(R_0(3q/8)^2\) independent
vectors since \(J\le q/8\) eventually. In using the minor we take
the first \(M\) input powers of \(z\) and project to the indicated
output powers after multiplication. Using the bound
\(R_0\ge (1-2M/q)Mq^2\ge 3Mq^2/4\) obtained above, we have
\(\dd_q^I(m)\ge(27/256)M/q\ge c_p\min(1,m^2/q)\).
The case \(m=0\) is immediate. The upper and difference bounds follow
by restricting the original maps. The substitution for negative widths
preserves every ideal \(\sigma^i(R)S\), so the formula depends only
on the absolute width.
\end{proof}

\sect{An explicit finitely presented discrete example}\label{discrete}
Let \(\Delta\) be the free class-two nilpotent group on the eight letters
\(u,v,h,k,z,\gamma,U,V\). One finite presentation kills
\([[x,y],w]\) on all triples of generating letters. Adjoin two generators
\(e_1,e_2\), with the following two relators in the free product
\(\Delta*F(e_1,e_2)\). For a group ring expression \(C=\sum n_g g\) let
\([C;e]\) mean the ordered product of \(g e^{n_g}g^{-1}\) in expansion
order, keeping repeated terms if necessary. Use \eqref{matrix} in
\(\Z[\Delta]\) with \(U,V\) formal letters. Set
\[
 \Pi=\big\langle\Delta,e_1,e_2\mid
 [\gamma-1;e_1]=1,\quad [-P;e_1][R(\gamma-z);e_2]=1\big\rangle .
\]
For definiteness expand products from left to right in the order written.
There is a retraction onto \(\Delta\) killing the two new letters.
Map \(\Delta\) to the inverse limit of \(Q_q\) by the indicated generators
with \(U=u^\alpha,V=v^\alpha\). Write \(\Pi_n\) for the kernel at level \(n\).

\begin{corollary}\label{explicit}
For this single finite presentation and any prime,
\[
  q^{-5}b_1(\Pi_n;\F_p)=4-\dd_q(m_n)+O_p(1/n).
\]
The subgroups are the standard matrix congruence kernels of one representation
for each fixed \(\alpha,p\). In particular \(\alpha=\sum_{j\ge3}p^{j!}\)
gives nonconvergence, including that of Ces\`aro means.
\end{corollary}
\begin{proof}
The kernel of \(\Delta*F(e_1,e_2)\to\Delta\) is free on the conjugates
of \(e_i\) by elements of \(\Delta\), by the reduced word description of a
free product. Abelianization of the kernel after imposing the relators
therefore gives the left \(\Z[\Delta]\)-module presented by the two rows
of \(B\). In the split extension defining \(\Pi_n\), abelianization takes
coinvariants by \(\Delta_n=\ker(\Delta\to Q_q)\) and adds the abelianization
of \(\Delta_n\). The latter needs at most \(8+\binom82\) generators, by
projecting to \(\Z^8\) and intersecting the central commutator subgroup.
The former contribution modulo \(p\) is exactly Proposition~\ref{red}.
The integral elementary matrices in \eqref{embed} below identify the finite
levels with the required congruence images. The assertion about the
factorial parameter follows from Section~\ref{digits}.
\end{proof}

Equivalently the same two rows evaluated in
\(\F_p[[\varprojlim Q_q]]\) give a finitely presented module whose
coinvariant dimensions are those of Proposition~\ref{red}, by taking
the quotient of the presentation. No infinite relator is used in \(\Pi\).

\sect{A fixed polynomial representation of a graph manifold}\label{graph}
Write \(x_{ij}(a)=1+aE_{ij}\) and abbreviate \(x_{ij}(1)\) to \(x_{ij}\).
The embedding of \(Q_q\) in \(D_n\) used here is
\begin{equation}\label{embed}
 \gamma=x_{12},\quad u=x_{23},\quad v=x_{24},\quad
 h=x_{13},\quad k=x_{14},\quad z=x_{54}.
\end{equation}
The first five entries generate the indicated five-coordinate
semidirect product by direct multiplication, and the sixth entry is independent and central in it.
In particular the six coordinates of an ordered product can be recovered
over \(\Z/q\). Use \(U=x_{23}(T)\), \(V=x_{24}(T)\). These are the only
extra letters needed in \eqref{matrix}.

\begin{corollary}[Finite group-ring entries in a group with simple Lie algebra]\label{iw}
Let \(G=\SL_5(\Z_p)\) with \(K_n=\ker(G\to D_n)\). Evaluate
\eqref{matrix} via \eqref{embed}, \(U=x_{23}(\alpha)\),
\(V=x_{24}(\alpha)\), and take its cokernel \(A_\alpha\) on free left
\(\Omega=\F_p[[G]]\)-modules. This is a codimension-one module with
\[
 \frac{q}{N_n}\dim_{\F_p}(A_\alpha)_{K_n}
       =4-\dd_q(m_n)+O_p(1/n).
\]
In particular the failure of the leading term in
\cite[Theorem 2.3]{CE} occurs with a two-by-two presentation supported
on finitely many group elements of this single \(G\).
\end{corollary}
\begin{proof}
For \(g=\gamma,u,v,\gamma z^{-1}\), the order in \(D_n\) is \(p^n\).
Right and left multiplication by \(g-1\) on \(\Omega\) are injective.
Indeed a vector killed at all levels has constant coefficients on the
corresponding cyclic orbits. On projection down one level each orbit
sum maps to \(p\) times an orbit sum and vanishes. This proves the
claim in the inverse limit. The triangular matrix thus gives a free
resolution of length one, and the dual matrix is injective by the
same reasoning on the other side. Its cokernel is nonzero since all
entries augment to zero. Hence the first nonvanishing
\(\operatorname{Ext}^i_\Omega(A_\alpha,\Omega)\) occurs at \(i=1\).
At level \(n\) the presentation splits into \(N_n/q^6\) copies of
\eqref{matrix} by left cosets of \(Q_q\). Apply Proposition~\ref{red}.
\end{proof}

\begin{proposition}\label{base}
There is a closed oriented connected three-manifold \(Y\) with a map
\(\phi:\pi_1 Y\to\SL_5(\Z[T])\) whose image contains
\eqref{embed}, \(U,V\) and all constant \(x_{ij}\). For every \(p,n,\alpha\)
the reduction is onto \(D_n\). For its cover \(Y_n\), the isomorphism type
of \(H_1(Y_n;\Z)\) is independent of \(\alpha\) for fixed \(p,n\), and
for every field \(K\)
\[
 b_1(Y_n;K)=62N_n/q+O(N_n/q^2).
\]
\end{proposition}
\begin{proof}
Glue two copies of \(\Sigma_{16,1}\times S^1\) along the boundary torus
by exchanging the two oriented circle coordinates. Here \(\Sigma_{16,1}\)
is the genus \(16\) oriented surface with one boundary circle. Choose the
surface bases so the specified boundary loop is the product of commutators
\([a,b]=aba^{-1}b^{-1}\) (reverse the basis order and swap entries if needed).
The gluing has determinant \(-1\). Take the fibre images
\(f_1=x_{13}\), \(f_2=x_{54}\). On the first handle of the two pieces
use respectively
\[
 [x_{52},x_{24}]=x_{54},\qquad [x_{12},x_{23}]=x_{13}.
\]
Both members of each commutator commute with the corresponding fibre.
On further handles use pairs \((x_{ij},1)\) for all \(i\ne j\) with
\(i\ne3,j\ne1\) in piece one and \(i\ne4,j\ne5\) in piece two.
There are thirteen pairs in each list. The last two pairs in the first
piece are \((U,1),(V,1)\), and those in the second are trivial.
These prescriptions commute with the fibres and agree across the torus.

The only missing constant elementary generators are
\(x_{35}=[x_{32},x_{25}]\) and \(x_{41}=[x_{42},x_{21}]\).
Their inclusion gives surjectivity at every level. Indeed powers give
all elementary parameters over \(\Z/q\), and elementary elimination over
this local ring works with a unit pivot in each primitive column. Signed
row exchanges and diagonal pairs of units are elementary, as seen from
\(w(t)=x_{ij}(t)x_{ji}(-t^{-1})x_{ij}(t)\) and \(w(t)w(-1)\).
Counting independent columns over \(\F_p\) and dividing by \(p-1\)
gives the asserted order of \(D_1\). Each successive reduction has
kernel the additive trace-zero matrices over \(\F_p\), of size \(p^{24}\).
The same elimination with one entry solved by the determinant near the
identity gives dimension \(24\) over \(\Q_p\).

Write \(J_i\subseteq D_n\) for the two piece images. The extra letters
are already powers of constant generators in \(J_1\) after evaluation.
Thus \(J_i\) and the edge image \(E=\langle f_1,f_2\rangle\) are fixed,
with \(|E|=q^2\). The graph of the cover has vertex sets \(D_n/J_i\)
and edge set \(D_n/E\), with incidence by projection. There are
\(e=N_n/q^2\) edges and \(v_0\le2e\) vertices.

Each lifted piece is a circle bundle over the surface cover cut out by
the map to \(J_i/\langle f_i\rangle\). The latter has degree \(|J_i|/q\).
At the group level the fibre kernel is generated by the \(q\)-th power of
the original fibre. The extension splits because the covered surface
has boundary and free fundamental group. Each boundary component covers
the original boundary with degree \(q\), since the other fibre has order
\(q\) modulo this fibre. Its pure \(q\)-th power and the fibre \(q\)-th
power give an integral basis on the lifted torus. In the homology of
the piece, the pure boundary lifts add to zero. Their sum projects to
zero on the surface and has degree zero on the original circle, whereas
the lifted fibre has degree \(q\). These are the only relations among
the boundary lifts and the fibre, by the usual polygon presentation of
an oriented surface with boundary. Together with lifts of the handle
basis they present the piece homology.

Consequently the integral edge maps are determined by the coset graph,
with boundary and fibre exchanged, independently of \(\alpha\).
The first homology is the cokernel of the edge maps to the piece homologies
extended by the free cycle group of the graph. This description follows
by cutting along the lifted tori and using the homology exact sequence
for the union, and the extension splits as abelian groups. For the dimension
estimate the sum of the piece dimensions is
\[
 \sum_{i=1}^2\frac{N_n}{|J_i|}\left(2+31\frac{|J_i|}{q}\right)
 =62N_n/q+2v_0.
\]
The edge maps cost at most \(2e\) and the graph adds at most \(e\).
\end{proof}

\sect{Four surgery components and hyperbolization}\label{surgery}
Choose words in \(\pi_1 Y\) lifting the indicated letters. Keep them
fixed. In the integral group ring on these words use the triangular matrix
\[
 B_c=\begin{pmatrix}
 c+\gamma-1&0\\
 -(U-1)(V-1)&c+(u-1)(v-1)(\gamma-z)
 \end{pmatrix}.
\]
Use \(c=0\) for Theorem~\ref{main}. For Theorem~\ref{tors} take \(c>8\)
divisible by every prime under consideration.

\lead{Realizing the two rows simultaneously.}
We describe the matrix extension of the scalar construction
\cite[Lemma 4.1]{H}. Start with two disjoint small oriented disks with
boundary components \(K_1,K_2\). For each row start a further small disk,
with all four initial disks disjoint. For each signed occurrence of a
group word in column \(j\), band the corresponding row disk to a separate
small transverse meridian disk of \(K_j\), with the specified intersection
sign. Choose the path of the band, relative to paths from the basepoint,
to end at the translate labelled by the word when its start is at the
identity lift. A path can represent any such label since loops can be
moved off the initial local balls except at their ends. Finitely many
arcs with distinct endpoints can be taken embedded and pairwise disjoint
in dimension three, then thickened to narrow bands. The two row disks
are disjoint from each other, and the two column disks are disjoint from
each other. Intersections between the two families are allowed. Fix the
disk framings of the four boundaries.

Do surgery on these four curves to obtain \(Y_c\). The trace of the surgery
is obtained by attaching four 2-handles to the product on \(Y\). Their
attaching loops are nullhomotopic, so the trace has fundamental group
\(\pi_1Y\), and the other end maps onto it by the reversed handle description.
In any finite quotient \(D\) of \(\pi_1Y\), with covers denoted by a subscript
\(D\), every handle has \(|D|\) lifts. In the lifted trace the new generators
of relative degree two over \(Y_D\) all lift to absolute classes by capping
cores with the lifted disks. The group in degree two relative to the other
end has the dual basis of reversed handles. The map of these capped classes
to that group is the intersection matrix
\[
 \begin{pmatrix}0&C\\ C^{t}&0\end{pmatrix},
 \qquad C=\text{matrix of right multiplication by } B_c
                   \text{ on }\Z[D]^2.
\]
Indeed different lifts in one family are disjoint, the framings give zero
diagonals, and a meridian disk in row \(i\) based at \(g\) meets the column
boundary based at \(gw\) with the prescribed sign for word \(w\).
The order of the two families may interchange \(C\) and its transpose.
Classes from \(H_2(Y_D)\) pair trivially since every attaching curve bounds.
The exact sequence relative to the surgered end therefore gives a kernel
\(\cok C\oplus\cok C^t\) over \(H_1(Y_D;\Z)\).
For clarity, this extension splits integrally. In the link exterior the
map to \(H_1(Y_D)\) is onto with kernel generated by meridians. Intersection
with the bounding disks defines a retraction onto the free group of
meridians, one coordinate per lifted disk. The filling slopes have zero
image in \(H_1(Y_D)\), so quotienting by them preserves the splitting.
Thus
\begin{equation}\label{surg}
 H_1((Y_c)_D;\Z)\simeq H_1(Y_D;\Z)\oplus\cok C\oplus\cok C^t.
\end{equation}

\lead{One hyperbolic manifold for all evaluations.}
Apply Auckly--Kim--Melvin--Ruberman \cite[Theorem A, p.~2]{AKMR} to
the smooth closed oriented \(Y_c\) with the trivial finite group action.
It gives an invertible \(\Z[\pi_1Y_c]\)-homology cobordism \(W\) from
\(Y_c\) to a closed hyperbolic \(M\). Composition with its inverse and
projection to \(Y_c\) gives a retraction on \(W\), with the coefficient
map used in that theorem. Both inclusions give homology isomorphisms
with these coefficients. In particular the image of \(\pi_1 M\) in
\(\pi_1Y_c\) is full, since degree zero with the regular system is free
abelian on the cosets of the image. For either end the relative complex
over this group ring is bounded, free and acyclic, hence contractible
by splitting from the bottom. Tensoring with \(\Z[D]\) therefore preserves
acyclicity. All finite covers in \eqref{surg} are transferred at once.
Use the composite
\[
 \pi_1 M\twoheadrightarrow\pi_1 Y_c\twoheadrightarrow\pi_1 Y
                 \xrightarrow{\phi}\SL_5(\Z[T])
\]
for \(\Phi\). It has nontrivial kernel since an unused handle in the
second piece survives already in \(H_1(Y;\Z)\) and maps trivially.
Evaluation at any transcendental parameter is injective on the polynomial
ring, proving the common-kernel statement.

\lead{The leading term and integral invariants.}
For \(D=D_n\), the right action of \(B_c\) splits into \(N_n/q^6\)
copies on cosets of \(Q_q\). Modulo \(p\) the two transposed blocks
have equal nullity, and \(c\) disappears. Equations \eqref{surg} and
Propositions~\ref{base}, \ref{red} give
\[
 \frac{q}{N_n}b_1(M_n(\alpha);\F_p)
   =62+O(q^{-1})+\frac{2}{q^5}\dim_{\F_p}\cok B
   =70-2\dd_q(m_n)+O_p(1/n).
\]
For \(c>8\) the two diagonal blocks of \(C\) are invertible over \(\Q\):
the summands other than \(cI\) have operator norm at most \(2\) and
\(8\), respectively, by the permutation basis. The integer \(|\det C|\)
is independent of \(U,V\) by block triangularity. The two finite summands
in \eqref{surg} have joint order \(|\det C|^2\), while the whole base
homology is fixed by Proposition~\ref{base}. This proves the additional
assertions of Theorem~\ref{tors}.

\lead{Standard powers if desired.}
Fix \(s\ge1\) for odd \(p\), or \(s\ge2\) for \(p=2\), and restrict to
\(\alpha\equiv0\bmod p^s\). All maps have a common level-\(s\) cover,
with dense image in \(K_s=\ker(\SL_5(\Z_p)\to D_s)\).
The closed subgroup generated by \(p^n\)-th powers in \(K_s\) equals
\(K_{s+n}\). In fact raising \(1+p^i X\) to the \(p\)-th power preserves
the leading matrix in the next graded piece for \(i\ge s\) by binomial
expansion. Iteration gives all graded pieces from \(s+n\) onwards, and
successive approximation gives the equality. The factorial parameter
can be started later and all subsequent constructions allow any finite
prefix. Thus the phenomenon persists for this pro-\(p\) power tower.

\sect{Endpoint tests and an explicit oscillating parameter}\label{digits}
Let \(a_n\) be the signed representative in \((-p^n/2,p^n/2]\), so that
\(m_n=|a_n|\). Then \(m_n\) is nondecreasing. A jump is an index \(r\ge2\)
with \(a_r\ne a_{r-1}\). At a jump,
\begin{equation}\label{jump}
 p^{r-1}/2\le m_r\le p^r/2,
\end{equation}
since the difference is a nonzero multiple of \(p^{r-1}\).
The jump set is finite exactly for \(\alpha\in\Z\).
For \(\alpha\notin\Z\) write its jump indices in increasing order as \(r_i\).

\newpage
\begin{proposition}\label{test}
For \(\alpha\notin\Z\), the following are equivalent:
\begin{enumerate}\renewcommand{\labelenumi}{\textup{(\alph{enumi})}}
\item \(70\) is a cluster value of \(L_n\).
\item \(\liminf m_n/p^{n/2}=0\).
\item \(\sup_i(r_{i+1}-2r_i)=+\infty\).
\end{enumerate}
In this case \(L_n\) diverges. Its Ces\`aro averages have \(70\) as a
cluster value exactly when \(\sup_i r_{i+1}/r_i=+\infty\). In the latter
case the averages along \emph{each} arithmetic progression have a cluster
set containing \([70-c_p,70]\).
\end{proposition}
\begin{proof}
The two-sided estimate proves (a) equivalent to (b). On
\([r_i,r_{i+1})\) the numerator is constant and comparable to
\(p^{r_i}\) by \eqref{jump}, so the minimum of the ratio occurs at the
last index. This gives (c). At jumps the normalized rank is at least
\(c_p\) for all sufficiently large \(r_i\). Thus the other cluster values
cannot all equal \(70\).

Whenever \(r\) is a large jump, the entire block
\(r\le n\le 2r-4\) has \(m_n^2\ge p^n\) by monotonicity and
\eqref{jump}. Hence the average defect \(70-L_n\), averaged up to \(2r\)
on any fixed progression, has lower limit at least \(c_p\) along these
cutoffs. Here the uniform error \(O_p(1/n)\) averages to zero.
If the successive ratios are unbounded, take cutoffs \(r_{i+1}-1\)
with \(r_i/r_{i+1}\to0\). The indices before \(2r_i\) are negligible,
and from \(2r_i\) to the cutoff the sum of the rank bounds is at most
\(\sum_{n\ge 2r_i}p^{2r_i-n}\). This proves approach to \(70\)
on every progression. Consecutive running averages of a bounded sequence
differ by a quantity tending to zero, giving the stated interval.

Conversely, if successive ratios are eventually bounded by \(A\), take
the last jump \(r\le N/2\). For large \(N\) one has \(r>N/(2A)\).
The block \([r,2r-4]\) therefore occupies a positive fraction up to
\(N\), also on any fixed progression. The average defect stays bounded
away from zero.
\end{proof}

\lead{A parameter requiring no rank searches.}
For \(\alpha=\sum_{j\ge3} p^{j!}\) and \(p\) odd the jumps, apart from
a finite prefix, are \(j!+1\). For \(p=2\) there is also a jump at
\(j!+2\), as the residue just above half the modulus becomes the positive
representative at the next step. In either case the successive ratios
are unbounded. The preceding proof applies to the discrete example as
well with \(4\) and \(1\) in place of \(70\) and \(2\).
This parameter is transcendental. Indeed for the integer partial sums
\(A_j\), any nonzero \(f\in\Z[T]\) vanishing at \(\alpha\) would give
\(p^{(j+1)!}\mid f(A_j)\). For large \(j\) the integer \(f(A_j)\)
is nonzero and \(O_f(p^{(\deg f)j!})\) in ordinary absolute value,
which is impossible.

\begin{proposition}\label{nb}
For \(\alpha\notin\Z\) satisfying Proposition~\ref{test}(a),
the generating series of the mod-\(p\) Betti numbers of the hyperbolic
covers has natural boundary \(|z|=p^{-23}\).
\end{proposition}
\begin{proof}
Put \(b_n=70-L_n\), extending by zero for \(n<1\). Take jumps
\(s_j=r_{i+1}\) for which \(s_j-2r_i\to\infty\). Passing to a
diagonal subsequence we may assume \(b_{s_j+k}\to d_k\) for each
\(k\in\Z\). For \(k<0\) the last jump before \(s_j+k\) is \(r_i\)
for large \(j\), so \(d_k=0\) by the upper bound. At \(k=0\) the lower
bound gives \(d_0\ge2c_p\).

Here is the analytic argument. The formal boundary sum
\(B(\theta)=\sum b_ne^{in\theta}\) acts on smooth tests by integrating
against normalized circle measure term by term, since the test Fourier
coefficients decay faster than any power (integrate by parts).
It is the weak limit of the radial sums. On any arc of holomorphic
continuation it coincides with a smooth function there. On that arc the
weak limit of \(e^{-is_j\theta}B\) must be zero by integration by parts.
On the whole circle its weak limit equals
\(D=\sum_{k\ge0}d_ke^{ik\theta}\) by bounded convergence against the
summable Fourier coefficients. Such a one-sided sum cannot vanish on
an arc unless it vanishes everywhere. Indeed evaluate it against
\((1-we^{-i\theta})^{-1}\). This gives \(\sum_{k\ge0}d_kw^k\)
inside the disk and zero outside. Near a smaller arc one can insert
a smooth cutoff equal to zero there and one outside the original arc.
The pairing now depends holomorphically on \(w\) through that smaller
arc, by uniform differentiation of the smooth tests away from the pole.
The identity theorem would give \(d_0=0\), a contradiction.

Thus \(\sum b_nw^n\) has no arc of continuation. Subtracting the
geometric series for \(70\) cannot change this conclusion, since one
could shrink an arc to avoid \(1\). Finally
\(b_1(M_n;\F_p)=\kappa_p p^{23n} L_n\), proving the assertion.
\end{proof}

\sect{Prescribing sparse values and measuring the parameter sets}\label{measure}
\begin{lemma}\label{mesh}
Let \(t\in[0,c_p/2]\). At every sufficiently large \(n\) there exists
\(0\le m\le\lceil\sqrt q\rceil\) with
\(\left|\dd_q(m)-t\right|\le 4/\sqrt q\).
Moreover any integer \(m'\) in this range within \(\eta\sqrt q\) of
\(m\) has \(\left|\dd_q(m')-t\right|\le 4/\sqrt q+4\eta\).
\end{lemma}
\begin{proof}
Use the first crossing from \(0\) to \(\lceil\sqrt q\rceil\) in
Theorem~\ref{square}. The difference bound applies whether or not the
ranks are monotone.
\end{proof}

If the residue modulo \(p^b\) has already been fixed, one can meet it
by moving \(m\) by at most \(p^b\) in the indicated range once
\(p^b\le\sqrt q\). Thus for any sequence \(t_j\in[0,c_p/2]\)
and increasing levels with \(n_j-2n_{j-1}\to\infty\), one can choose
a single parameter with
\[
 L_{n_j}(\alpha)=70-2t_j+
 O_p\big(1/n_j+p^{n_{j-1}-n_j/2}\big).
\]
This approximation concerns prescribed sparse levels. The same
choice works in Corollary~\ref{explicit} with target \(4-t_j\).
No adjustment of the group or of the finite relations is involved.

\begin{proof}[Proof of Theorem~\ref{spacing}]
The preceding construction proves sufficiency. For necessity suppose
\(N-2n\le C\) for infinitely many disjoint successive pairs
\((n,N)=(n_j,n_{j+1})\), where \(C\ge0\) is fixed. Prescribe limiting
rank defects \(t=0\) at the first members and
\(t=\delta=c_p p^{-C}/16\) at the second members, with targets
\(70-2t\) or \(4-t\), as appropriate. By the uniform error this would
force \(\dd_{p^n}(m_n)\to0\) and \(\dd_{p^N}(m_N)\to\delta\)
along the pairs. The lower bound first gives \(m_n=o(p^{n/2})\).
It also gives, for large pairs,
\[
 m_N^2\le (2\delta/c_p)p^N\le p^{2n}/8.
\]
Thus \(a_N\) lies strictly inside \((-p^n/2,p^n/2)\) and reduces to
\(a_n\), forcing equality as integers. The upper bound then yields
\(\dd_{p^N}(m_N)\le m_n^2/p^N\to0\), a contradiction.
\end{proof}

\lead{Accuracy away from the endpoint.}
For targets \(70-2t_j\) with \(\eps\le t_j\le c_p/2\) one can remove
the \(1/n_j\) error from the hyperbolic interpolation estimate.
In fact the exact answer at nonnegative width \(m\) has the form
\(A_n-2q^{-5}\dim(T_m I)\) by \eqref{surg}, with \(A_n\) independent
of \(m\) by Proposition~\ref{base}. It starts at \(70+O_p(1/n)\)
and at \(\lceil\sqrt q\rceil\) is at most \(70-2c_p+O_p(1/n)\).
The rank difference bound in Theorem~\ref{square} still holds after
restricting to \(I\). Taking the first unrestricted crossing and then moving to the nearest
width in the required residue class gives error \(O(p^{n_{j-1}-n_j/2})\).

\lead{Category.}
For a fixed progression, rational target in \([70-c_p,70]\),
tolerance \(1/j\) and starting bound \(j\), attaining the tolerance at
some later level in the progression is an open condition on \(\Z_p\)
by finite reduction. It is dense by Lemma~\ref{mesh} and the uniform error.
The conditions that there be two successive jumps \(r<s\) with \(r>j\)
and \(s>jr\) are also open dense. Indeed after any prefix force a
later jump by choosing a different lift of the signed representative,
keep that representative for the desired length, and then force another
jump. Intersect these countably many open dense conditions, also excluding
the countably many algebraic parameters if desired. The intersection
is dense by nesting residue balls of strictly increasing depth inside
the successive open sets. Propositions~\ref{test} and \ref{nb} now prove
Theorem~\ref{main}.

\lead{Dimension upper bounds.}
Use \(|p|_p=p^{-1}\). Approach to \(70\) implies \(m_n\le p^{n/2}\)
infinitely often. This is a limsup of unions of \(O(p^{n/2})\) balls
of diameter \(p^{-n}\). For each exponent \(s>1/2\) the corresponding
sum of \(s\)-powers over all large \(n\) tends to zero as the starting
level grows. Hence the dimension is at most \(1/2\). If the Ces\`aro
averages approach \(70\) along a subsequence, the jump ratio test implies
\(m_n\le p^{\eps n}\) infinitely often for every \(\eps>0\), using
\(n=r_{i+1}-1\) along large ratios. Ordinary integers also satisfy this.
The same covering gives dimension zero.

\lead{Dimension lower bound with all progressions.}
Schedule a sequence of pairs (progression, target) repeating every
progression and every rational \(t\in[0,c_p/2]\) on it infinitely often.
Choose \(n_j\) on the scheduled progression with
\(n_j>j^2(n_{j-1}+j+10)\), \(n_0=0\). Let
\(b_j=\lfloor n_j/2\rfloor-j\). At level \(n_j\) take the integer
\(m\) from Lemma~\ref{mesh}. Fix digits at positions
\(b_j,\ldots,n_j-1\) equal to the corresponding digits of \(m\)
(position zero is the units digit). All other positions are free.
These blocks are disjoint. The least nonnegative residue differs from
\(m\) by less than \(p^{b_j}\), so it is below \(q/2\) for all large
\(j\). The rank difference bound, also valid just past the endpoint
\(\lceil\sqrt q\rceil\), makes the error tend to zero. This gives the
whole interval of cluster values on every progression.

If \(f(n)\) is the number of free positions below \(n\), then
\(\liminf f(n)/n=1/2\). Indeed the fraction decreases within each fixed
block and increases between blocks, and at \(n_j\) all earlier blocks
occupy at most \(n_{j-1}=o(n_j)\) positions. Give the free digits independent
uniform weights. Each compatible ball of depth \(n\) has mass
\(p^{-f(n)}\le p^{-sn}\) for all large \(n\) and each fixed \(s<1/2\).
Any set of positive diameter lies in a ball of that diameter in the
\(p\)-adic metric, and singletons have zero mass. Summing over any
sufficiently fine cover gives a lower bound of one for its sum of
\(s\)-powers. This proves the lower bound and completes
Theorem~\ref{params}.

\sect{The spectrum of the exact difference}\label{spectrum}
\begin{proof}[Proof of Theorem~\ref{rates}]
All terms independent of \(\alpha\) in Proposition~\ref{red} and the
surgery formula cancel. Thus
\[
 E_n(\alpha)=2\dd_q^I(m_n)
\]
exactly. Corollary~\ref{resrk} proves the bounds. For \(\alpha\ne0\)
let \(\theta(\alpha)=\liminf_n(\log_p m_n)/n\). The inequalities give
\(\rho(\alpha)=\max(0,1-2\theta(\alpha))\).
We give the dimension calculation explicitly. For \(0\le t<1\), the
condition \(\theta\le t\) implies infinitely many \(m_n\le p^{(t+\eps)n}\)
for any \(\eps>0\). The preceding covering argument gives upper
dimension \(t\) on letting \(\eps\) decrease to zero.

For \(0<t<1/2\) fix \(n_j\) increasing so fast that
\(n_{j-1}/n_j\to0\) and \(n_{j-1}<\lfloor tn_j\rfloor\).
Prescribe zero digits from \(\lfloor tn_j\rfloor\) through \(n_j-1\)
and otherwise choose free digits with the uniform product distribution.
This forces \(\theta\le t\) off zero. The free-digit count gives mass
at most \(p^{-sn}\) to every sufficiently deep level-\(n\) ball for
each \(s<t\). For \(0\le t'<s\), the mass of all events
\(m_n\le p^{t'n}\) summed over \(n\) is finite. By the union bound on
tails, almost surely only finitely many occur. Using countably many
\(t'\) tending to \(t\) shows \(\theta=t\) almost surely, and the same
mass estimate gives dimension at least \(t\). The case \(t=0\) is
nonempty by the factorial example. For \(r=0\), the unrestricted uniform
digit distribution has \(\theta=1\) almost surely, by the same tail
argument with every \(t'<1\). Its level-\(n\) balls have mass \(p^{-n}\),
which gives dimension one. This proves the formula.
\end{proof}

\clearpage
\sect{Scope and dependencies}
The finite presentation, the square-root estimate and the parameter tests
use only the calculations here. The topology uses the labelled surgery
idea of \cite{H} in matrix form. The passage to hyperbolicity uses precisely
the twisted homology and invertibility clauses of \cite[Theorem A]{AKMR}.
No arithmetic realization or equivariant main conjecture is required.
The parameter is part of the dense representation. The explicit
nonconvergent example uses transcendental \(p\)-adic entries. This leaves
open the analogous construction with algebraic entries, with a faithful
hyperbolic representation, or with a residual tower on the presented
discrete group. The estimates do not classify all limit points away
from the upper endpoint.

\lead{One obstruction for algebraic parameters.}
If \(\alpha\) has algebraic degree \(d\ge2\), evaluation of its integral
minimal polynomial \(f\) at \(a_n\) gives a nonzero integer divisible
by \(p^n\) with absolute value \(O_f((1+m_n)^d)\).
Hence \(m_n\gg_f p^{n/d}\) eventually. A nonintegral rational parameter
has the same bound with \(d=1\). In degrees one and two the endpoint
mechanism of Proposition~\ref{test} is therefore impossible outside
\(\Z\). This does not rule out oscillation confined to smaller values.
A separate question is whether \(\dd_q^I(m)\) has a limit along widths
with \(m/\sqrt q\) tending to a specified positive constant.

\lead{Reading the two normalizations.}
For the discrete group the index is \(q^6\). Its two characteristic
scales in Corollary~\ref{explicit} are \(q^6\) for the index and
\(q^5\) for homology. In the hyperbolic example these are instead
\(\kappa_p q^{24}\) and \(q^{23}\). Neither example has positive
first Betti number gradient at the index scale. In Theorem~\ref{tors}
the difference of the modular and rational Betti numbers counts exactly
the cyclic \(p\)-primary summands, since reduction of an integral free
summand contributes one, and each finite cyclic summand contributes one
precisely when its order is divisible by \(p\). Thus this count alone
exhibits the same oscillation after subtracting the rational leading term.

\noindent AI tools used: ChatGPT
\end{document}